\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads

\kiwititle{Projections of Gorenstein Hilbert vectors}{Two-entry projections and least tails of Gorenstein Hilbert vectors}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
For a standard graded Artinian Gorenstein algebra of socle degree $d$, fix $h_i$ and let $i<j\le d/2$. We determine the interval of possible values of $h_j$ in characteristic zero and in characteristic greater than $d$. A single algebra attains all the lower endpoints, and another attains all the upper endpoints. The lower bound comes from an isotropic space obtained by following kernels along a pencil. In particular the least value of $h_i$ permitting a strict drop at the next step is $d(i+3)-i^2-3i+1$. For $d\ge4$ we also determine the least codimension admitting strict decreases at every step from degree one to the middle.
\end{abstract}
\maketitle

\section{The two-entry problem}

Fix one value of a Gorenstein Hilbert function. How far can a later
value fall before the middle degree? In socle degree four the first
drop occurs at $(1,13,12,13,1)$~\cite[Proposition~3.1]{MZ}. In higher socle degrees several
entries can fall, and minimizing them separately need not, a priori,
give a realizable vector. We show that all the minima can be attained
at once. The same calculation gives every possible value of any
one of the later entries.

Throughout, the field has characteristic zero or characteristic
strictly greater than the socle degree.

Let $h_r=\dim A_r$ for a standard graded Artinian Gorenstein algebra with socle degree $d$. Fix
\[
             1\le i< j\le\lfloor d/2\rfloor,\qquad h_i=n\ge1.
\]
All other entries are free, including the codimension $h_1$ when $i>1$.

Write $D=d-i$. Take degree-$D$ monomials in the ordered variables $y,u_1,u_2,\ldots$ in \emph{colex} order. The smaller exponent at the largest index where they differ comes first. The variable $y$ has the lowest index. Let $b_l(M)$ be the number of distinct degree-$l$ divisors of the first $M$ monomials, with $b_l(0)=0$. Thus $b_D(M)=M$.

Let $F_l(s)$ be the Macaulay bound for growth from $s$ at degree $l$ to degree $l+1$. In the greedy $l$-binomial expansion replace each $\binom a b$ by $\binom{a+1}{b+1}$. Set $F_l(0)=0$ and denote iteration from degree $i$ up to $j$ by $F_{i\to j}$.

\begin{theorem}\label{th:projection} The possible values of $h_j$ are exactly all integers in
\begin{equation}\label{eq:projection}
 \boxed{\displaystyle
  \left[\ \min_{M\ge0:\ M+b_i(M)\le n}
      \{b_j(M)+b_{d-j}(M)+n-M-b_i(M)\},\quad F_{i\to j}(n)\ \right].}
\end{equation}
Moreover for fixed $i,d,n$ there is a \emph{single} algebra attaining all lower endpoints for $i<j\le\lfloor d/2\rfloor$, and one algebra attaining all upper endpoints.
\end{theorem}

For example, take $d=4$, $i=1$ and $n=13$. The first ten cubics are
all those in $y,u_1,u_2$. Thus $b_1(10)=3$, $b_2(10)=6$ and
$10+3=13$. The next cubic is infeasible. For $0\le M<10$,
counting the divisors gives $13+2b_2(M)-M-b_1(M)=14$ at
$M=3,6,8$ and $13$ otherwise. Thus the minimum occurs at
$M=10$, where it equals $6+6+13-13=12$. This recovers Stanley's vector
$(1,13,12,13,1)$~\cite{Stanley}.

For $i=1$ this determines the componentwise least Hilbert vector in each codimension and socle degree. In socle degrees four and five, symmetry then gives the full classification. The interval property for $h_2$ was known in characteristic zero~\cite[Theorem~2.3]{Zanello}. The new information is the exact minimum. For larger socle degrees we do not assert that arbitrary choices of intermediate entries satisfying every pairwise constraint can be realized simultaneously.

We can also prescribe the size of an adjacent drop and ask how small
the preceding entry can be.

\begin{theorem}\label{th:drop}
Let $1\le i<\lfloor d/2\rfloor$. For a positive integer $\delta$, set
\[
 q_*=\min\{q\ge1:q-b_{i+1}(q)\ge\delta\}.
\]
The least $h_i$ for which $h_i-h_{i+1}\ge\delta$ is
\begin{equation}\label{eq:least}
 \sum_{l=0}^D b_l(q_*)+\sum_{l=0}^i b_l(q_*).
\end{equation}
For a strict drop ($\delta=1$) this minimum is $d(i+3)-i^2-3i+1$.
It can be attained with $h_{r-1}-h_r=1$ for every $2\le r\le i+1$.
\end{theorem}

\begin{corollary}\label{cor:descending}
For $d\ge4$ and $f=\lfloor d/2\rfloor$ the least codimension
admitting $h_1>h_2>\cdots>h_f$ is
\[
 \begin{cases}
 f^2+4f+1 & d=2f,\\
 f^2+5f+3 & d=2f+1.
 \end{cases}
\]
Every larger codimension also occurs.
\end{corollary}

\subsection{The minimum problem}
Migliore, Nagel and Zanello~\cite[Question~12]{ref1} left open
which codimensions and socle degrees make their lower bound on
$h_2$ sharp. Theorem~\ref{th:projection} answers this question
in characteristic zero or greater than $d$. Their bound is sharp
exactly when it equals the lower endpoint in~\eqref{eq:projection}
for $i=1$, $j=2$, a finite comparison. The extension
in~\cite{Davis} answers the question over every field.
Boij and Zanello~\cite{BZ} excluded $(1,10,9,10,1)$ in characteristic
different from two. Ahn, Migliore
and Shin~\cite[Theorem~4.1]{AMS} excluded $(1,19,17,19,1)$ in characteristic
zero. For further results in socle degree four see~\cite{CGIZ,ref3}.

For the example in~\cite[pp.~2--3]{ref2} the least vector is
$(1,125,95,77,71,77,95,125,1)$. Migliore, Nagel and Zanello left open whether their lower bound $70$
for the middle entry is attained. Ahn~\cite[Theorem~3.1]{Ahn} proved
that it is not. Migliore, Nagel and Zanello determined sharp asymptotics in degree
four~\cite{ref1} and then for every fixed socle
degree~\cite[Theorems~2.4 and~3.6]{ref2}. Numbering and page
references here refer to the preprints.

Migliore and Zanello~\cite[pp.~1--2]{MZ} classified the vectors in
socle degrees four and five through codimensions $17$ and $25$
respectively over arbitrary fields. In degree four,
\eqref{eq:projection} gives $n-\min h_2=2,2,3$ at $n=21,22,23$,
respectively, sharpening the bounds in~\cite[Proposition~3.8]{ref3}.
Another family with prescribed codimensions comes from the full
Perazzo forms $\sum_T z_T T$, where $T$ runs through \emph{all}
monomials of degree $d-1$ in a fixed number of variables and the
$z_T$ are new variables. The full Perazzo conjecture predicts
minimality at these codimensions~\cite[Conjecture~2.7]{ref4},
\cite[Conjecture~2.6]{ref3}. Capasso~\cite[Theorem~5.9]{ref5}
states this minimality.

Zanello's Gorenstein Interval Conjecture~\cite{Zanello} asks whether
one can interpolate a symmetric pair of entries while holding
\emph{every} other entry fixed. Park, Stanley and
Zanello~\cite[Corollary~3.5]{PSZ} proved it in socle degree at most five.
OpenAI Codex and Davis~\cite{ZCD} report counterexamples in every
socle degree at least $14$. In characteristic zero,
Correia~\cite{Correia} studies the middle entry for $d\ge6$ when
all entries below degree $\lfloor d/2\rfloor-1$ are maximal and
the entry in that degree has a prescribed deficit at most $h_1-1$.
In~\eqref{eq:projection} only $h_i$ and its symmetric mate are
prescribed.

\subsection{Outline of the proof}
A drop gives a nonzero kernel of multiplication by $P^{j-i}$ on
$A_i$ for a general linear form $P$. The successive kernels of
powers of $P$ yield counts $x_l$ satisfying Macaulay growth.
The radical of the pairing defined by $P^{d-2i}$ accounts for at
least $\sum_{l>i}x_l$ dimensions. Following $\ker(P^{j-i})$ along a
pencil produces an isotropic space of dimension at least
$\sum_{l\le i}x_l$ modulo this radical. Nondegeneracy on the quotient
requires room for twice that dimension. After compression into
monomials the resulting inequality becomes $M+b_i(M)\le n$.
The apolar construction realizes this bound, and a reflection of
weights gives one prefix minimizing every later entry.
The companion proof of unimodality in four variables~\cite{Four}
also follows kernels of varying linear forms.

The manuscript merged into my repository on 14 December 2026
(commit \texttt{3118f7bb}) already contains the two-entry theorem,
simultaneous attainment, the thresholds for adjacent drops and the
least codimensions in Corollary~\ref{cor:descending}. On 27 December
2026 OpenAI Codex and
Davis~\cite{Davis}, \href{https://github.com/1337isnot1337/solved-conjectures/blob/9f502afeb/results/gorenstein-hilbert-minima/AUDIT.md}{crediting the earlier manuscript},
extended the two-entry interval to arbitrary fields using noncommutative
rank and a different construction for the upper part of the interval. Our proof uses differentiation along
the pencil and interpolation over the given field.
Farzan Ahmed Hossain subsequently contributed Lean formalizations
of their all-fields result and their counterexamples to the interval
conjecture~\cite{Davis,ZCD}.

\section{Colex and a contraction lemma}\label{sec:colex}

The lower shadows of a colex prefix are themselves prefixes. In particular,
\begin{equation}\label{eq:shadow}
               b_l(M)=\min\{s:F_l(s)\ge b_{l+1}(M)\}\quad (1\le l<D).
\end{equation}
Indeed the largest degree-$l$ divisor of a degree-$(l+1)$ monomial is obtained by deleting its smallest-index factor. Grouping by this divisor gives consecutive blocks in the order of those divisors, with size equal to the smallest index in the divisor (number variables from one). The first $s$ blocks have total size $F_l(s)$. For $l=1$ this is $\binom{s+1}2$. For $l>1$ write $s=N_l(a)+e$, where $N_l(a)=\binom{a+l-1}l$ and $0\le e<N_{l-1}(a+1)$. The complete part contributes $N_{l+1}(a)$. The remaining $e$ divisors are the next variable times the first $e$ in degree $l-1$, contributing $F_{l-1}(e)$. This is the binomial recursion. We use Macaulay's theorem~\cite{BH} that adjacent Hilbert entries of a standard graded algebra satisfy the growth bound $F_l$.

The following elementary substitute for a generic-initial-space argument will be useful. For a space $R$ of symmetric $m$-linear forms on a vector space $V$, write $R X^a$ for contraction with $a$ copies of $X\in V$. Assume $R\ne0$ and extend to an algebraic closure when taking general points.

\begin{lemma}\label{lem:contraction} Assume the characteristic is zero or greater than $m$. For a general $X$, the numbers
\[
                       x_l=\dim R X^{m-l},\quad 0\le l\le m,
\]
satisfy $x_0=1$ and $x_{l+1}\le F_l(x_l)$ for $1\le l<m$.

\end{lemma}
\begin{proof} Put $T_l=R X^{m-l}$, $T_{-1}=0$, and $K_l=\ker(X:T_l\to T_{l-1})$. Then $\dim K_l=x_l-x_{l-1}$, with $x_{-1}=0$, because the maps are surjective. We claim that contracting $K_{l+1}$ by any $Y$ lands in $K_l$. Write its element as $X^{m-l-1}g(X)$ with $g(X)\in R$ and $X^{m-l}g(X)=0$. We may take $g$ locally rational in $X$ by constant-rank elimination, through any prescribed kernel value. Differentiate the last identity in direction $Y$ to obtain
\[
           (m-l)Y X^{m-l-1}g(X)=-X^{m-l}\partial_Y g(X)\in T_l .
\]
The left side is killed by $X$ as well. This proves the claim.

Thus the spaces $K_l$ form an inverse system. Their orthogonals in the corresponding degrees of $\operatorname{Sym} V$ form an ideal, taking $K_l=0$ for $l>m$. Its quotient has Hilbert entries $\dim K_l$, with $x_0=1$ by polarization. Adjoining a free variable gives the cumulative entries $x_l$, proving the lemma by Macaulay.\end{proof}

\section{From a drop to a sequence of dimensions}

For necessity extend scalars to the algebraic closure. Identify $A_d$ with the field. By the perfect pairing an element of $A_l$ is a symmetric $(d-l)$-linear form on $V=A_1$, with multiplication by $X\in V$ acting by contraction. Products of subspaces denote spans. Set
\[
               t=j-i,\qquad m=d-j+1,\qquad e=d-2i ,
\]
so $e\ge2t$, $m\ge j+1$, $D=m+t-1$.

Think of $x_l$ as the number of degree-$D$ monomials in a prefix
having exactly $l$ factors other than $y$. Then $\sum_{l=0}^r x_l$
counts its degree-$r$ divisors, as proved in~\eqref{eq:weights} below.
In this model $C(x)$ is $M+b_i(M)$ and $G(x)$ is the drop
$M+b_i(M)-b_j(M)-b_{d-j}(M)$. We first obtain the inequalities
on these quantities without assuming the counts come from a prefix.

\begin{proposition}\label{prop:cost}
Suppose $\delta=n-h_j>0$. There exist nonnegative integers $x_0,\ldots,x_D$ with $x_0=1$, $x_{l+1}\le F_l(x_l)$ for $1\le l<D$, and
\begin{equation}\label{eq:cost}
 \begin{aligned}
 G(x)&:=\sum_{l=m}^D x_l-\sum_{l=i+1}^{j}x_l\ \ge\ \delta,\\
 C(x)&:=\sum_{l=0}^D x_l+\sum_{l=0}^i x_l\ \le\ n.
 \end{aligned}
\end{equation}
\end{proposition}

\noindent\emph{Proof of Proposition~\ref{prop:cost}, growth and drop bounds.}

For general $P\in V$ put
\[
       U_a=\ker(P^a:A_i\to A_{i+a}),\quad
       R_a=P^{a-1}U_a\subset A_{i+a-1}\quad (1\le a\le e),\quad U_0=0 .
\]
Thus $\dim R_a=\dim U_a-\dim U_{a-1}$. Local rational sections through arbitrary kernel values exist on the open set of constant ranks. Differentiating $P^a u(P)=0$ in direction $X$ gives $P^a\partial_X u=-a X P^{a-1}u$, whence $\partial_X u\in U_{a+1}$ and
\begin{equation}\label{eq:chain}
                            R_a V\subset R_{a+1}\quad(a<e).
\end{equation}

Set $R=R_t$, a space of $m$-linear forms, and $c_l=\dim R A_{m-l}$ for $0\le l\le m$. Put $q=\dim U_t$. The spaces $P^t A_i$ and $K=U_t A_{D-j}$ are orthogonal in degrees $j,d-j$. Since $\dim P^t A_i=n-q$, perfect pairing gives
$h_j\ge n-q+\dim K$. Thus $q\ge\delta+\dim K>0$.
For $1<a\le t$, if $R_a=0$, then~\eqref{eq:chain} gives
$R_{a-1}V=0$. There are no socle elements below degree $d$,
so $R_{a-1}=0$. Thus $R_t=0$ would imply $R_1=\cdots=R_t=0$, contradicting $\dim U_t=q>0$.

Choose general $X\in V$. Define
\begin{equation}\label{eq:profile}
 x_l=\begin{cases}
       \dim R X^{m-l} & 0\le l\le m,\\
       \dim R_{d-i+1-l} & m\le l\le D .
      \end{cases}
\end{equation}
The definitions agree at $m$, and $\sum_{l=m}^D x_l=q$.
Lemma~\ref{lem:contraction} gives growth through degree $m$.
Above $m$, use the inverse system with $R_1,\ldots,R_t$ in
descending degrees $D,\ldots,m$ and all contractions of $R_t$
below. By~\eqref{eq:chain} this is closed under contraction.
Macaulay's theorem applied to its dual quotient gives the remaining
growth inequalities.

For $0\le b<t$ take the nested subspaces $P^b U_t A_{D-j-b}\subset K$ (the subscripts are nonnegative since $D-j=e-t\ge t$). Multiplication by $P^{t-1-b}$ kills the next subspace and gives $R A_{D-j-b}$ of dimension $c_{i+1+b}$. Hence
\[
       \dim K\ge\sum_{l=i+1}^j c_l\ge\sum_{l=i+1}^j x_l.
\]
This gives $G(x)\ge\delta$. We prove the remaining bound
$C(x)\le n$ in Section~\ref{sec:pencil}.

\section{The pencil and its isotropic span}\label{sec:pencil}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:cost}]
Consider the symmetric pairing on $A_i$ given by $(u,v)\mapsto P^e u v$, whose associated map $B=P^e:A_i\to A_{d-i}$ has kernel $U_e$. By \eqref{eq:chain},
\begin{equation}\label{eq:radical}
       \dim U_e=\sum_{a=1}^e\dim R_a
          \ \ge\ q+\sum_{l=i+1}^{m-1}c_l
          \ \ge\ \sum_{l=i+1}^D x_l .
\end{equation}
Here for $a>t$ we used $R_a\supset R_t A_{a-t}$, and $m-(e-t)=i+1$.

Follow the subspace $U_t$ along $P+zX$ with the \emph{same} $X$ as in \eqref{eq:profile}. For any two rational kernel sections $u(P+zX)$ and $v(P+sX)$ regular about zero, we have the identity in two independent parameters
\begin{equation}\label{eq:pencil}
                         P^e u(P+zX)v(P+sX)=0 .
\end{equation}
Indeed express $(s-z)P=s(P+zX)-z(P+sX)$ and expand the $e$-th power. Each term contains $t$ copies of one of these linear forms since $e\ge2t$. It kills the corresponding section. Cancel $(s-z)^e$.

Let $L\subset A_i$ be the span of all Taylor coefficients at zero of all these sections. Comparing coefficients in \eqref{eq:pencil}, $L$ is totally isotropic. The pairing modulo its radical is nondegenerate, so
\begin{equation}\label{eq:rank}
                         \operatorname{rank} B\ \ge\ 2\dim B L .
\end{equation}
To count the right side, let $u^{(b)}$ denote the coefficient of $z^b$ in $u(P+zX)$. For $0\le b\le m$ one has
\begin{equation}\label{eq:terms}
      P^{t-1+b}u^{(b)}=(-1)^b\binom{t-1+b}b X^b P^{t-1}u^{(0)},
                 \qquad P^{t+b}u^{(b)}=0 .
\end{equation}
In fact expand $P=(P+zX)-zX$ in $P^{t-1+b}u(P+zX)$. Any term with $t$ copies of $P+zX$ vanishes, so at least $b$ factors $zX$ are required, giving exactly the displayed coefficient. With one more power of $P$ at least $b+1$ are needed.

Now take $b=e-t+1+k=m-i+k$ for $k=0,\ldots,i$ in succession. Multiply $B u^{(b)}$ by $P^k$. By \eqref{eq:terms} all earlier orders are killed, and the current images span $R X^{m-i+k}$, of dimension $x_{i-k}$. The coefficients in \eqref{eq:terms} are nonzero, and every $u^{(0)}\in U_t$ is available. Let $L_b$ be the span of all coefficients of order at most $b$.
Multiplication by $P^k$ on $BL_b$ factors through $BL_b/BL_{b-1}$.
Hence $\dim(BL_b/BL_{b-1})\ge x_{i-k}$. These dimensions add, giving
\[
              \dim B L\ge \sum_{l=0}^i x_l .
\]
Combining \eqref{eq:radical} and \eqref{eq:rank} with $n=\dim U_e+\operatorname{rank}B$ proves the cost bound of \eqref{eq:cost}.
\end{proof}

\section{Compressing the sequence and attaining the lower bound}

\begin{proposition}\label{prop:compress}
If nonnegative integers $x_0,\ldots,x_D$ satisfy the conditions
of Proposition~\ref{prop:cost}, there is a prefix of length $M$ with
$M+b_i(M)\le n$ and $M+b_i(M)-b_j(M)-b_{d-j}(M)\ge\delta$.
\end{proposition}
\begin{proof}
Call the number of non-$y$ factors in a monomial its weight. Given \eqref{eq:cost}, take the prefix ending with the $q$-th monomial of weight at least $m$, where $q=\sum_{l=m}^D x_l$. Let $M$ be the prefix length and $x'_l$ the number of its terms of weight $l$, so $x'_0=1$. Then
\begin{equation}\label{eq:weights}
                         b_r(M)=\sum_{l=0}^r x'_l.
\end{equation}
Indeed a degree-$r$ monomial is a divisor precisely when multiplying it by $y^{D-r}$ gives a prefix member, since replacing any extra factors by $y$ can only move a term earlier.

Among monomials of weight at least $m$, the $m$ largest factors give consecutive blocks indexed in colex order on $u_1,u_2,\ldots$. At weight $l\ge m$ the number of terms in the first $s$ blocks is exactly $F_{m\to l}(s)$ (including $s$ for $l=m$), by iteration of the block calculation in Section~\ref{sec:colex}. Thus all $q$ high-weight terms of our prefix fit within the first $x_m$ blocks, since $x_l\le F_{m\to l}(x_m)$. If the final block has index $s$, its first term already has weight $m$, by filling the other positions with $y$. So $x'_m=s\le x_m$.

For $l<m$ the weight-$l$ terms after omitting $y$ are exactly the degree-$l$ divisors of those first $s$ block indices. Deleting factors gives earlier terms. Conversely the non-$y$ factors of any earlier weight-$l$ term can be extended to a degree-$m$ index by filling with $u_1$, which still gives an index no later than the last one. To see this directly, compare the factor lists in decreasing order. If the first $l$ factors tie, the filler $u_1$ is at most each remaining factor of the last index. Therefore by \eqref{eq:shadow} and Macaulay growth $x'_l\le x_l$ for $l\le m$. From \eqref{eq:weights} and the unchanged high-weight total,
\[
 \begin{aligned}
 M+b_i(M)&=C(x')\le C(x)\le n,\\
 M+b_i(M)-b_j(M)-b_{d-j}(M)&=G(x')\ge G(x)\ge\delta.
 \end{aligned}
\]
\end{proof}

\begin{proposition}\label{prop:realize}
For every $M\ge0$ with $M+b_i(M)\le n$, one algebra over the given
field has $h_r=b_r(M)+b_{d-r}(M)+n-M-b_i(M)$ for $i\le r\le D$.
\end{proposition}
\begin{proof}
For any feasible $M>0$ take the apolar algebra of
\begin{equation}\label{eq:apolar}
              \sum_{T} z_T\, y^{i-1} T
                   +\sum_{a=1}^{n-M-b_i(M)} w_a^d ,
\end{equation}
with the $T$ running through the prefix, all $z_T,w_a$ fresh variables. This is the inverse-system version of the trivial-extension construction~\cite{Stanley}, with extra pure powers. The apolar algebra is the ring of constant-coefficient differential operators modulo those killing the form~\cite{IK}. Differentiation to a scalar provides the perfect pairing. The divisors of degree $l\le D$ of the $y^{i-1}T$ are exactly those of the prefix.
Indeed, write a divisor as $y^a S$ with $y\nmid S$. Then $S\mid T$,
so $y^{D-\deg S}S$ is in the prefix by replacing the other factors
of $T$ by $y$. Since $a+\deg S\le D$, this member is divisible by
$y^a S$. The reverse inclusion is immediate.

 For $i\le r\le d-i$ the degree-$r$ operators on old variables alone thus give dimension $b_r(M)$, since distinct monomial operators acting nontrivially on a fixed term give distinct monomials. Those involving one $z_T$ differentiation give the pure old-variable monomials of degree $d-r$, of dimension $b_{d-r}(M)$. Two such differentiations give zero. The pure powers each add one, independently. In particular the degree-$i$ dimension is $n$ and the degree-$j$ dimension is the expression in \eqref{eq:projection}. For $M=0$ use $n$ pure powers alone.
\end{proof}

\section{Simultaneous minimization and the rest of each interval}

\begin{proposition}\label{prop:common}
For fixed $d,i,n$, one feasible prefix maximizes the drop for every
$j$. For each $j$ the feasible prefixes realize every integer drop
from zero through this maximum.
\end{proposition}
\begin{proof}
The feasible $M$ form an initial interval. Read the colex list up to the largest feasible $M$ and track the drop $M+b_i(M)-b_j(M)-b_{d-j}(M)$. By \eqref{eq:weights} a term of weight $r$ adds
\[
                    \mathbf 1_{r\ge d-j+1}-\mathbf 1_{i+1\le r\le j}.
\]
Each increment is $0$ or $\pm1$. Starting at zero, the drop reaches every integer through its maximum. This proves all intermediate values up to $h_j=n$.

Group consecutive terms with the same tail in $u_2,u_3,\ldots$. For a tail of degree $p$ the weights increase through $p,\ldots,D$ by filling the remaining slots with $y,u_1$. The net increment on $p,\ldots,r$ is the difference between its intersection counts with $[d-j+1,D]$ and $[i+1,j]$. This is nonpositive for every $j$ when $p+r\le d+1$, and nonnegative for every $j$ when $p+r\ge d+1$. Indeed the reflection $v\mapsto d+1-v$ exchanges the two intervals and carries each counted high value to a counted low one in the first case, each low to a high one in the second. A complete block always has nonnegative increment since $r=D$ gives $p+r\ge d+1$ for $p\ge i+1$.
For $p\le i+1$ it contains both intervals in full and the increment
is zero.

Within a block the increments are first nonpositive and then nonnegative. Thus the maximum on a possibly truncated block is at one of its endpoints, counting the position before the block. Keep every complete block. If the last block is truncated,
use the following rule, breaking ties in favour of inclusion.
\[
 \text{Keep the partial block}\quad\Longleftrightarrow\quad p+r\ge d+1.
\] This gives a common maximizing prefix for all drops. If the feasible list is empty apart from $M=0$, use that choice.
\end{proof}

\begin{proposition}\label{prop:upper}
For fixed $d,i,n$, every integer $n\le s\le F_{i\to j}(n)$ occurs
as $h_j$, and one algebra attains all the upper endpoints.
\end{proposition}
\begin{proof}
For values $s\ge n$ of $h_j$, Macaulay gives the upper bound in \eqref{eq:projection}. Start with the first $F_{i\to j}(n)$ degree-$j$ monomials and put $y=1$. This is a finite order ideal of monomials in the $u$ variables (closed under divisors), with exactly $n$ of degree at most $i$ by \eqref{eq:shadow} and~\eqref{eq:weights}
with $j$ in place of $D$. Indeed each $F_l$ is strictly increasing
because each colex block is nonempty. Thus taking successive
shadows reverses the growth steps exactly. By removing maximal monomials of degree above $i$ trim to any size $s\in[n,F_{i\to j}(n)]$ while retaining this low part.

Realize the resulting order ideal as a Cartesian set of projective points in the chart $y=1$. To each exponent vector $\alpha$ associate $(1,\alpha_1,\ldots,\alpha_v)$, using all $v$ variables that occur. Its evaluation rank at degree $l$ is the number of retained monomials of degree $\le l$. Indeed the Newton polynomials $\prod_k\prod_{a=0}^{\beta_k-1}(u_k-a)$ form a degree-filtered basis. Those with $\beta$ outside the order ideal vanish on it, and those inside give triangular evaluations with nonzero diagonal, using any order extending divisibility. Let $\xi$ denote the linear forms with the point coordinates. For the inverse polynomial $\sum_\xi \xi^d$ the degree-$r$ dimension for $r\le j$ is the evaluation rank at $r$. The powers $\xi^{d-r}$ are independent since $d-r\ge j$ and evaluation is already onto at $j$. Applying an operator of degree $r$ gives the evaluation
vector in these independent powers, multiplied by $d!/(d-r)!$.
This gives $h_i=n$, $h_j=s$. Choosing $j=\lfloor d/2\rfloor$ without trimming realizes the upper endpoints simultaneously, by \eqref{eq:shadow}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:projection}]
Propositions~\ref{prop:cost} and~\ref{prop:compress} bound every
positive drop by the largest feasible prefix drop. The empty
prefix covers zero. Propositions~\ref{prop:realize}
and~\ref{prop:common} realize the lower intervals and simultaneous
minima. Proposition~\ref{prop:upper} and Macaulay growth give the
remaining assertions. We used an algebraic closure only to prove the necessity of the bounds.
All factorials through $d!$ are units, so the constructions work
over the original field.
\end{proof}

\section{Adjacent drops}

\begin{proof}[Proof of Theorem~\ref{th:drop}]
The defining set for $q_*$ is nonempty. At $q=N_D(a)$ we have
$b_{i+1}(q)=N_{i+1}(a)$, which grows more slowly than $N_D(a)$.
Here $m=D$, so Proposition~\ref{prop:cost} gives
$x_D-x_{i+1}\ge\delta$. Repeated use of~\eqref{eq:shadow} and
Macaulay growth gives $x_l\ge b_l(x_D)$ for $l\le D$.
Thus $x_D-b_{i+1}(x_D)\ge\delta$ and $x_D\ge q_*$.
Monotonicity now gives $x_l\ge b_l(q_*)$, proving the lower bound
in~\eqref{eq:least}. Conversely $x_l=b_l(q_*)$ satisfies the growth
conditions by~\eqref{eq:shadow}, and has $G(x)\ge\delta$. Apply
Propositions~\ref{prop:compress} and~\ref{prop:realize}
with $n=C(x)$ to attain the bound.

For the first strict drop, $q_*=i+3$, with $b_l(q_*)=\min(l+1,i+3)$ by the first monomials on two variables. Indeed for $q\le i+2$ one has $b_{i+1}(q)=q$, while
$b_{i+1}(i+3)=i+2$. Substitution gives
\[
             h_i\ \ge\ \binom{i+2}2+\binom{i+3}2+(d-2i-1)(i+3)
                =d(i+3)-i^2-3i+1.
\]

The threshold is attainable with $h_{r-1}-h_r=1$ at \emph{every} step $2\le r\le i+1$. Take an order ideal on two variables with degree counts
\[
     x_l=\begin{cases}
       \min(l+1,i+3)&0\le l\le D,\\
       d+3-l&D< l\le d-1 ,
     \end{cases}
\]
for instance the first $x_l$ monomials in each degree in order of increasing exponent of the second variable. Homogenize each to degree $d-1$ with a third variable and sum the resulting terms each multiplied by its own fresh variable. The resulting monomials of degree $d-1$ have as their
degree-$l$ divisors precisely the homogenizations to degree $l$
of the original monomials of degree at most $l$. Thus as in
\eqref{eq:apolar}, with $C_l=\sum_{a=0}^l x_a$ the entries are $h_r=C_r+C_{d-r}$ for $1\le r\le d-1$. This gives \eqref{eq:least} for $\delta=1$ at $r=i$, and $h_{r-1}-h_r=x_{d-r+1}-x_r=1$ in the indicated range.
\end{proof}

The strict threshold exceeds the bound $\tfrac12(i+3)(2d-3i)$
of~\cite[Proposition~2.6]{ref2} by $\binom{i+2}2$. For the
Bernstein--Iarrobino example~\cite{BI} discussed in
\cite[Example~2.5]{ref2}, $d=16$ and $h_7=91$, $h_8=90$.
Here $91$ is the least entry permitting a drop. A drop of two requires $q_*>10$ in place of $q_*=10$,
increasing at least the $b_D$ term of~\eqref{eq:least}.
Thus $90$ is optimal at $91$, as noted in~\cite[Example~2.5]{ref2}.
For $i=1$ the threshold is $4d-3$. For $d\ge6$, Ahn and
Shin~\cite{ref6} constructed nonunimodal vectors with $h_1=4d-3$.
They also showed that if $h_1=4d-4$ and no internal entry exceeds
$h_1$, all internal entries are equal. See Park and Shin~\cite[p.~73]{PS},
who also treat $h_2=4d-3$.

\begin{proof}[Proof of Corollary~\ref{cor:descending}]
A strict last drop forces $h_{f-1}$ to meet the threshold of
Theorem~\ref{th:drop} at $i=f-1$. The preceding $f-2$ strict drops
give $h_1\ge h_{f-1}+f-2$. Substituting $d=2f$ or $2f+1$ gives the
two stated bounds. The construction in that theorem attains both
inequalities with equality. Adding pure $d$th powers in fresh
variables increases each internal entry by the same amount, hence
realizes every larger codimension. See also~\cite[Corollary~2.4]{ref3}
for existence in large codimension.
\end{proof}

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean proofs cover the interval, simultaneous attainment and
the thresholds for drops, in the characteristic range stated here.
The main declarations for Theorem~\ref{th:projection} are \texttt{exact\_two\_entry\_projection} and
\texttt{simultaneous\_endpoint\_algebras}. The proof of Macaulay
growth adapts \href{https://github.com/anthropics/fermats-last-theorem/tree/6e837e75355538c7f80bab5b956861e86c4eacc2}{Anthropic's Lean development}
under the Apache~2.0 license.
For the drop thresholds in Theorem~\ref{th:drop}, see
\path{leastCost_isLeast} and \path{permits_first_strict_drop_iff}.
The module \path{IntermediateFirstDrop} treats the successive unit
drops, and \path{descending_half_exists_iff_parity} gives
Corollary~\ref{cor:descending}. These declarations use Lean~4.35.0 and Mathlib v4.35.0 with only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

The 66 project modules accompany the manuscript in \path{anc/formalization}.
From the extracted ZIP's root directory, run \texttt{python3 anc/replay.py}
to verify their SHA-256 checksums and replay the proof.

The file \path{anc/chronology.json} contains the earlier text
and the GitHub record of the merge of 14~December 2026
(commit \texttt{3118f7bb25}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the theorems in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par


\begin{references}
\bibitem{Davis}
OpenAI Codex and C.~Davis, \href{https://github.com/1337isnot1337/solved-conjectures/tree/d8d67664cf67339a1034140ebc59287a088f9fa5/results/gorenstein-hilbert-minima}{Pairs of Gorenstein Hilbert function entries over every field}, \emph{Solved conjectures}, 27 December 2026, revision \texttt{d8d67664}.

\bibitem{MZ}
J.~Migliore and F.~Zanello, Stanley's nonunimodal Gorenstein $h$-vector is optimal, \emph{Proc. Amer. Math. Soc.} \textbf{145} (2017), 1--9. \doiref{10.1090/proc/13381}. \arxivref{1512.01433}.

\bibitem{ref1}
J. C.~Migliore, U.~Nagel and F.~Zanello, On the degree two entry of a Gorenstein $h$-vector and a conjecture of Stanley, \emph{Proc. Amer. Math. Soc.} \textbf{136} (2008), 2755--2762. \doiref{10.1090/S0002-9939-08-09456-2}. \arxivref{math/0609414v3}.

\bibitem{ref2}
J. C.~Migliore, U.~Nagel and F.~Zanello, Bounds and asymptotic minimal growth for Gorenstein Hilbert functions, \emph{J. Algebra} \textbf{321} (2009), 1510--1521. \doiref{10.1016/j.jalgebra.2008.11.026}. \arxivref{0801.1569}.

\bibitem{ref3}
L.~Bezerra, R.~Gondim, G.~Ilardi and G.~Zappalà, On minimal Gorenstein Hilbert functions, \emph{RACSAM} \textbf{118} (2024), article 29. \doiref{10.1007/s13398-023-01523-6}. \arxivref{2206.05572v3}.

\bibitem{ref4}
R.~Gondim, G.~Ilardi and G.~Zappalà, On minimal Gorenstein Hilbert functions, \arxivref{2206.05572v1} (2022).

\bibitem{ref5}
A.~Capasso, CW-complexes and minimal Hilbert vector of standard graded Artinian Gorenstein algebras, \arxivref{2502.13276v3} (2026).

\bibitem{ref6}
J.~Ahn and Y.~Shin, Nonunimodal Gorenstein sequences of higher socle degrees, \emph{Journal of Algebra} \textbf{477} (2017), 239--277. \doiref{10.1016/j.jalgebra.2017.01.008}.

\bibitem{BI}
D.~Bernstein and A.~Iarrobino, A nonunimodal graded Gorenstein Artin algebra in codimension five, \emph{Comm. Algebra} \textbf{20} (1992), 2323--2336.

\bibitem{IK}
A.~Iarrobino and V.~Kanev, \emph{Power Sums, Gorenstein Algebras, and Determinantal Loci}, Lecture Notes in Mathematics \textbf{1721}, Springer, 1999.

\bibitem{Stanley}
R.~P.~Stanley, Hilbert functions of graded algebras, \emph{Adv. Math.} \textbf{28} (1978), 57--83.

\bibitem{BH}
W.~Bruns and J.~Herzog, \emph{Cohen--Macaulay Rings}, revised ed., Cambridge University Press, 1998.

\bibitem{Zanello}
F.~Zanello, Interval conjectures for level Hilbert functions, \emph{J. Algebra} \textbf{321} (2009), 2705--2715.

\bibitem{PSZ}
S.~G.~Park, R.~P.~Stanley and F.~Zanello, Proof of the Gorenstein Interval Conjecture in low socle degree, \emph{J. Algebra} \textbf{523} (2019), 192--200.

\bibitem{Correia}
T.~Correia, Middle-entry intervals with a prescribed deficit in Gorenstein Hilbert functions, Zenodo, 9 December 2026. \doiref{10.5281/zenodo.24990826}.

\bibitem{Four}
A.~V\'azquez Velasco, \href{https://hexagonmath.org/2701.01425v1}{Unimodality of Gorenstein Hilbert functions in four variables}, Hexagon 2701.01425v1 (2027).

\bibitem{Ahn}
J.~Ahn, On the failure of Gorensteiness for the sequence $(1,125,95,77,70,77,95,125,1)$, \emph{J. Chungcheong Math. Soc.} \textbf{28} (2015), 537--543. \doiref{10.14403/jcms.2015.28.4.537}.

\bibitem{BZ}
M.~Boij and F.~Zanello, Some algebraic consequences of Green's hyperplane restriction theorems, \emph{J. Pure Appl. Algebra} \textbf{214} (2010), 1263--1270. \doiref{10.1016/j.jpaa.2009.10.010}.

\bibitem{AMS}
J.~Ahn, J.~C.~Migliore and Y.~S.~Shin, Green's theorem and Gorenstein sequences, \emph{J. Pure Appl. Algebra} \textbf{222} (2018), 387--413. \doiref{10.1016/j.jpaa.2017.04.010}.

\bibitem{CGIZ}
A.~Cerminara, R.~Gondim, G.~Ilardi and G.~Zappalà, On the Hilbert function of Gorenstein algebras of socle degree four, \emph{J. Pure Appl. Algebra} \textbf{224} (2020), 106434. \doiref{10.1016/j.jpaa.2020.106434}.

\bibitem{PS}
J.~P.~Park and Y.~S.~Shin, Gorenstein sequences of high socle degrees, \emph{J. Korean Math. Soc.} \textbf{59} (2022), 71--85. \doiref{10.4134/JKMS.j200690}.

\bibitem{ZCD}
OpenAI Codex and C.~Davis, \href{https://github.com/1337isnot1337/solved-conjectures/tree/4edace25989e66e7bd8b2efc881dcd3120729db5/results/zanello-gorenstein-interval}{Zanello's Gorenstein Interval Conjecture}, \emph{Solved conjectures}, 27 December 2026, revision \texttt{4edace25}.

\bibitem{Archive}
A.~V\'azquez Velasco, \emph{kiwi-math-slopdrop},
version 3.0.0, Zenodo, 30 December 2026. \doiref{10.5281/zenodo.25792506}.
\end{references}
\end{document}